\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,array}
\usepackage{tikz}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Products of Triangles Satisfy Hadwiger's (1957) Illumination Bound in Volume Form for Every Set of Points},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\title[A volume form of Hadwiger's bound for products of simplices]{Products of Triangles Satisfy Hadwiger's (1957) Illumination Bound in Volume Form for Every Set of Points}
\author{Dave Goel}
\subjclass[2020]{Primary 52A40; Secondary 52A20, 52C17, 60D05}
\keywords{illumination of convex bodies, Hadwiger's covering conjecture, unions of translates, sumset volume, simplices, products of simplices, exponential coupling, antipodal points}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\D}{\Delta}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25725086}{December 28, 2026, 18:20 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/VHWSM.KPQGH}{mathpreprints.org/VHWSM.KPQGH}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
A direction illuminates a point of a convex body if a short step from the point in this direction ends in the interior of the body. For a set $X$ of points of a convex body $K$ of dimension $d$, the volume of the union of the translates $K+x$ with $x$ in $X$, divided by the volume of $K$, is at most $2^d$. We prove that the least number of directions that illuminate all of $X$ is at most this volume ratio, for every set $X$ in every product of triangles, also with one further simplex of any dimension at least two as a factor. Equality holds exactly when the points of $X$ are pairwise antipodal. The same bound for all convex bodies would give the upper bound in Hadwiger's illumination conjecture. We do not prove this in general. For products of several simplices of higher dimension we prove the bound under conditions on the projections of $X$ to all factors but one, for example when each of these projections lies on the edges of its simplex. The main tool is a random assignment of directions to the points, by the exponential coupling of Angel and Spinka. We compare the expected number of directions used with the volume. On one simplex the expected number is at most the volume ratio for every set of points on the edges, with arbitrarily many points on each edge. We also prove that the volume ratio of any set of probability vectors is at least the sum of the suprema of their coordinates.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/VHWSM.KPQGH}{mathpreprints.org/VHWSM.KPQGH} and \href{https://github.com/david44hello/paper_illumination_volume_bound_simplices/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-28, 18:20 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25725086}{doi:10.5281/zenodo.25725086} (latest \href{https://doi.org/10.5281/zenodo.25725085}{25725085}) \textperiodcentered{} \href{https://github.com/david44hello/paper_illumination_volume_bound_simplices/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_illumination_volume_bound_simplices/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}\label{intro}

Let $K$ be a convex body, that is, a compact convex set of positive
dimension. Interiors, volumes and directions refer to its affine span.
A nonzero vector $v$ \emph{illuminates} a point $x\in K$ if
$x+sv\in\intr K$ for some $s>0$. All sufficiently small positive steps
then work. We also call $v$ a \emph{light} that serves $x$. An interior
point accepts every light. For a set $X\subseteq K$ of targets let
$m_K(X)$ be the least number of lights that together serve all of $X$,
with $m_K(\varnothing)=0$. This number is finite, since the relatively
open sets served by individual lights cover the compact body. We compare
it with the volume ratio
\[
 V_K(X)=\frac{|K+X|}{|K|},\qquad K+X=\bigcup_{x\in X}(K+x),
\]
where the union is measured in the affine span of $K+K$. Our question is
when
\begin{equation}\label{comparison}
 m_K(X)\le V_K(X).
\end{equation}

The question is motivated by Hadwiger's conjecture of 1957 \cite{H}, in
the illumination form of Boltyanski \cite{Bo}: the boundary of every
convex body of dimension $d$ can be illuminated by $2^d$ directions, and
fewer suffice unless the body is a parallelotope. Since $K+X\subseteq2K$
we always have $V_K(X)\le2^d$. Thus \eqref{comparison} for all convex
bodies and all target sets would give the upper bound $2^d$, and
\eqref{comparison} is a volume form of Hadwiger's bound, with a number
that depends on the targets in place of $2^d$. We do not prove this
general statement. In \cite{B} we proved \eqref{comparison} for finite
target sets in products of ellipsoids. Here we study simplices and their
products. The whole simplex of dimension $d$ needs only $d+1$ lights. The
content of \eqref{comparison} is how the number of lights depends on the
positions of the targets. Figure~\ref{midpoints} shows an example, and Table~\ref{results} lists the results.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=2.1]
\draw[dashed,gray] (0,0)--(2,0)--(1,1.7320508)--cycle;
\foreach \sx/\sy in {0.5/0,0.25/0.4330127,0.75/0.4330127}{
 \fill[slatenavy,opacity=0.25] (\sx,\sy)--(\sx+1,\sy)--(\sx+0.5,\sy+0.8660254)--cycle;}
\foreach \sx/\sy in {0.5/0,0.25/0.4330127,0.75/0.4330127}{
 \draw[slatenavy,thick] (\sx,\sy)--(\sx+1,\sy)--(\sx+0.5,\sy+0.8660254)--cycle;}
\begin{scope}[xshift=-1.75cm,yshift=0.43cm]
\draw[thick] (0,0)--(1,0)--(0.5,0.8660254)--cycle;
\foreach \px/\py in {0.5/0,0.25/0.4330127,0.75/0.4330127}{\fill (\px,\py) circle (0.028);}
\node at (0.5,0.3) {$K$};
\end{scope}
\node[gray] at (0.42,1.25) {$2K$};
\end{tikzpicture}
\caption{Left: a triangle $K$ and the set $X$ of its three edge midpoints.
Right: the three translates $K+x$ in the triangle $2K$. Their union has
area $\tfrac52|K|$, so $V_K(X)=\tfrac52$, and $m_K(X)=2$.}
\label{midpoints}
\end{figure}

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}@{}}
\toprule
Body $K$ & Target sets $X\subseteq K$ & Source\\
\midrule
\multicolumn{3}{@{}l}{\emph{The least number of lights is at most $V_K(X)$, with the equality case}}\\
products of triangles and at most one further simplex of dimension at least two
 & every set & Theorem~\ref{main}\\
products of simplices of dimensions at least two
 & every set whose projections to all factors but one satisfy at least one of five conditions, which may differ between factors & Theorem~\ref{restricted}\\
products of triangles with a convex body $A$ that satisfies the bound for its compact subsets
 & every set & Theorem~\ref{adjoin}\\
\midrule
\multicolumn{3}{@{}l}{\emph{The expected number of random labels is at most $V_K(X)$, with the equality case}}\\
one simplex & every set of points on the edges & Theorem~\ref{edge}\\
products of triangles & every set & Theorem~\ref{random}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Other quantities that are at most $V_K(X)$}}\\
one simplex & every set, with the sum of the coordinate suprema & Theorem~\ref{maxima}\\
products of simplices & every set, with the total weight of an explicit fractional illumination & Corollary~\ref{fractional}\\
\midrule
\multicolumn{3}{@{}l}{\emph{Earlier results}}\\
every convex body & every nonempty compact set, with the total weight of a
 fractional illumination & Gorodzha \cite[Prop.~1]{G}\\
one simplex & every finite set, number of lights, without the equality case & \cite[Prop.~12.1]{A}\\
products of ellipsoids & every finite set, number of lights & \cite[Theorem~1.1]{B}\\
\bottomrule
\end{tabular}
\caption{The bodies and target sets treated in this paper, and the closest
earlier results.}
\label{results}
\end{table}

\subsection*{Simplices, compatible and antipodal points}
We use the simplex of probability vectors
\[
 \D_d=\Bigl\{x\in\R^{d+1}:x_i\ge0,\ \sum_i x_i=1\Bigr\},\qquad
 \supp x=\{i:x_i>0\}.
\]
Both sides of \eqref{comparison} are unchanged by invertible affine maps, so this
covers all simplices. We call $\supp x$ the \emph{support} of $x$. Two points share the
positive coordinate $i$ if $i$ lies in both supports, and the values may differ. A light for $\D_d$ has coordinate sum zero. It
serves $x$ exactly when it is positive at every zero coordinate of $x$.
In particular the light $v_i$ with entry $-d$ at $i$ and $1$ elsewhere
serves exactly the points with $i\in\supp x$. All products below are
finite and nonempty, and the \emph{projection} of a set in a product to a
factor is the set of the components of its points in that factor.

Two distinct points of a convex body $K$ are \emph{antipodal} if they lie on
distinct parallel supporting hyperplanes of $K$, and \emph{compatible} if
some light serves both. Two distinct points are antipodal exactly when
they are not compatible. In $\D_d$ two points are compatible exactly when
their supports intersect, and in a product exactly when they are
compatible in every factor, where a point counts as compatible with itself. Section~\ref{labels} recalls the reasons.

\subsection*{Bounds for the number of lights}
\begin{theorem}\label{main}
Let $K$ be a product of one or more simplices of dimensions at
least two, with at most one factor of dimension greater than two.
For every $X\subseteq K$ the inequality $m_K(X)\le V_K(X)$ holds, with
equality exactly when every pair of distinct points of $X$ is antipodal
in $K$.
\end{theorem}

For several factors of dimension greater than two we need a condition on
the projections of $X$ to all of these factors but one. We use two notions for a
set $S\subseteq\D_d$. Its \emph{incidence graph} has the points of $S$ and the
$d+1$ coordinates as vertices, with an edge between $x$ and $i$ if $x_i>0$.
A \emph{merging} of the coordinates on a nonempty set $S$ is defined as
follows. Form the columns $C_i=\{x\in S:x_i>0\}$. Choose one
representative of each distinct inclusion-maximal nonempty column. Assign
every other coordinate to a representative whose column contains its
column, and add up the coordinates in each of these blocks. The result is
a map $\pi$ from $\D_d$ to a simplex with one coordinate for each
representative.

\begin{theorem}\label{restricted}
Let $K$ be a product of one or more simplices of dimensions at least
two, and let $X\subseteq K$ be nonempty. Suppose that for each factor
$\D_d$, except possibly one, the projection $S$ of $X$ to this factor
satisfies at least one of the following conditions.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item\label{condtriangle} The factor is a triangle, that is, $d=2$.
\item\label{condedge} Any two distinct points of $S$ that share at least two
positive coordinates both have support of size two.
\item\label{condmerge} There is a merging $\pi$ of the coordinates on $S$ that has at
most three representatives, or for which no two distinct points of $\pi S$ have more
than one positive coordinate in common.
\item\label{condcycle} Every simple cycle of the incidence graph of $S$ has length
divisible by four.
\item\label{conddegree} Every point of $S$ is compatible with at most
$\lfloor d/2\rfloor$ other points of $S$.
\end{enumerate}
Then $m_K(X)\le V_K(X)$, with equality exactly when every pair of distinct
points of $X$ is antipodal in $K$.
\end{theorem}

Condition \ref{condedge} holds for every set of points on the closed edges of
$\D_d$, with any number of points on each edge. It also allows points with
larger supports, as long as each of them shares at most one positive
coordinate with every other point. Condition \ref{condcycle} allows, for
example, any number of points such that the intersection of the supports of every two
distinct points is the same fixed pair of coordinates. Condition \ref{conddegree} holds for every set of at
most $1+\lfloor d/2\rfloor$ points. We do not know whether \eqref{comparison} holds
for all target sets in all products of simplices.

\subsection*{Random labels}
Except for the case of one simplex in Theorem~\ref{main} and for condition~\ref{condcycle}, our proofs use the
following random choice of lights. Choose $t$ uniformly in
$\intr\D_d$ and give every $x\in\D_d$ all labels in
\begin{equation}\label{rule}
 L_t(x)=\mathop{\rm arg\,max}_{1\le i\le d+1}x_i/t_i .
\end{equation}
Every such label $i$ has $x_i>0$, so the light $v_i$ serves $x$. This is
the exponential coupling of Angel and Spinka \cite[Section~2.2]{AS}, except
that we keep all labels in a tie. In a product $K$ of simplices make independent choices in the
factors and give each point all tuples of its labels in the factors. The
corresponding tuples of lights serve the point. Let $N_K(X)$ be the number of
distinct labels, or tuples of labels, that occur on $X$.

\begin{theorem}\label{edge}
Let $X\subseteq\D_d$ with $d\ge1$, and suppose that any two distinct points of $X$ that
share at least two positive coordinates both have support of size two. Then
\[
 \E N_{\D_d}(X)\le V_{\D_d}(X).
\]
In particular this holds for every subset of the union of all closed
edges. For $d\ge2$ equality holds exactly when distinct points of $X$ have
disjoint supports. For $d=1$ equality always holds.
\end{theorem}

\begin{theorem}\label{random}
Let $K$ be a product of one or more simplices of dimensions at least two,
and let $X\subseteq K$. Suppose that the projection of $X$ to each factor of
dimension at least three satisfies condition \ref{condedge} of
Theorem~\ref{restricted}. Then $\E N_K(X)\le V_K(X)$, with equality exactly
when every pair of distinct points of $X$ is antipodal in $K$. In particular this
holds for every set $X$ in a product of triangles.
\end{theorem}

The same random choice serves all these sets $X$, and the bound for the
expectation holds for each fixed $X$ separately. An individual draw can use more labels than
$V_K(X)$, as an example in Section~\ref{corners} shows. The labels on
triangles can also be combined with other convex bodies.

\begin{theorem}\label{adjoin}
Suppose a convex body $A$ satisfies \eqref{comparison} for every compact
subset of $A$. Let $T$ be a product of one or more triangles and $K=A\times T$.
Then \eqref{comparison} holds for every $X\subseteq K$.
For $b\in T$ write $X_b=\{a:(a,b)\in X\}$. Equality holds exactly
when both conditions below hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item Points of $X$ with different components in $T$ are antipodal in $K$.
\item Each nonempty fiber satisfies $m_A(X_b)=V_A(X_b)$.
\end{enumerate}
\end{theorem}

For example $A$ may be a single ellipsoid, a product of
intervals and planar ellipses, or a cone over an ellipsoid. For these bodies
\eqref{comparison} is proved for all target sets in \cite[Section~1]{B}.

\subsection*{A bound for the volume alone}
Theorem~\ref{restricted} also uses a lower bound for the volume ratio that
involves no lights.

\begin{theorem}\label{maxima}
For every $X\subseteq\D_d$ with $d\ge1$ we have
\[
 V_{\D_d}(X)\ge M(X),\qquad M(X)=\sum_i\sup_{x\in X}x_i .
\]
If $d\ge2$, equality holds exactly when distinct points of $X$ have
disjoint supports. For $d=1$ equality always holds.
\end{theorem}

Here $M(\varnothing)=0$. In Section~\ref{maximasection} we insert a third
quantity between the two sides when $X$ has at most $d+1$ points, the average
cost of building $X$ in random order. We also prove a version for all products
of simplices, with unions of boxes in place of coordinate suprema. It gives an
explicit fractional illumination of every target set $X$ in every product of
simplices, of total weight at most $V_K(X)$ (Corollary~\ref{fractional}). This means nonnegative
weights on lights such that the lights that serve any given point of $X$ have total weight at least one.

\subsection*{Earlier work}
The labels \eqref{rule} are the normalized form of Coupling~II of Angel and
Spinka \cite[Section~2.2]{AS}, and the picture on the simplex is in
\cite[Section~2.3]{AS}. The exact probability that two points receive the same
label, and its lower bound, are theirs \cite[Proposition~6]{AS}. We add the
comparison of the expected number of distinct labels with the volume of the
union of translates. For finite $X$ the sum $M(X)$ in Theorem~\ref{maxima} is
the max-Doeblin coefficient of the matrix with rows $x\in X$. Makur and Singh
\cite[Theorem~4]{MS} relate it to the least expected number of distinct values
in a coupling when the columnwise second largest entries sum to at most one.
Under this condition their construction also attains $M$ on all subfamilies at
the same time, by their equation (61) and nesting. We compare $M(X)$ with a
volume, without that condition, and our cycle condition \ref{condcycle} is a
different hypothesis for simultaneous attainment.

Gorodzha \cite[Proposition~1]{G} bounds a fractional illumination cost by the
volume ratio for every convex body. We count actual directions, and in
Corollary~\ref{fractional} we give the fractional weights explicitly. Schejter
\cite[Lemma~3]{S} uses the volume of a union of three translates to study
finite sets of boundary points of arbitrary convex bodies.

This paper continues two companion papers. In \cite[Proposition~12.1]{A} we
proved \eqref{comparison} for finite target sets in one simplex. We
strengthen that proof in Section~\ref{onesimplex} to determine the equality
case. The way in which labels in the factors combine in a product is that of \cite[Section~6]{B}. The
comparisons of labels with volume on triangles, on edges and under the other conditions of
Theorem~\ref{restricted} are the subject of this paper. All proofs are included.

\subsection*{Method}
Section~\ref{labels} collects facts on lights and closures. For a triangle we
compare the probability that a label occurs on $X$ with the area of a union of
rectangles (Section~\ref{arealabel}), and then estimate the parts of an
enlarged triangle that the translates leave uncovered
(Section~\ref{corners}). Section~\ref{onesimplex} treats the least number of
lights in one simplex. Section~\ref{productsection} integrates the expected
number of labels over slices of a product, and proves Theorems~\ref{main}
and~\ref{adjoin}. The next sections construct labels in simplices of higher
dimension: for supports that meet in at most one coordinate
(Section~\ref{starsection}), after merging coordinates
(Section~\ref{mergesection}), by coordinate maxima and under the cycle and
degree conditions (Sections~\ref{maximasection} and~\ref{assignments}), and for
several points on one edge (Section~\ref{edges}). Section~\ref{final} completes
the proofs of Theorems~\ref{restricted}, \ref{edge} and~\ref{random}. The
longest estimates, for the labels on edges, are in Appendices~\ref{highstars}
and~\ref{tetrahedron}.

\section{Labels, lights and closures}\label{labels}

Notation introduced inside one of the following sections or appendices is local to it,
unless we say otherwise.

\subsection*{Common lights}
Let $x,x'$ be distinct points of a convex body $K$. A common light at
$x,x'$ is equivalent to intersection of $x+\intr K$ and $x'+\intr K$, by
using a common small step and exchanging the two targets in the sum. A
zero step at two interior points can be perturbed. Separation of the two
open translates is precisely the existence of distinct parallel supporting hyperplanes at $x,x'$.
Hence two distinct points are antipodal exactly when they have no common
light, and exactly when their translates $x+K$, $x'+K$ have disjoint interiors.

In $\D_d$ every light has a negative entry $i$ and can serve only points
with $x_i>0$. The light $v_i$ serves all of them. Hence two points are
compatible exactly when their supports intersect, and $m_{\D_d}(X)$ is the least
number of indices that meet the support of every point of $X$.

A common light of two points in a product gives a common light in each
factor. If its component in a factor is zero, both points are interior in that
factor, and any nonzero direction there serves them. Conversely lights in the
factors combine to a light in the product, since steps can be shortened. Hence
two points are compatible in a product exactly when they are compatible in
every factor, where a point is compatible with itself.

Pairwise antipodal points have translates with disjoint interiors in $2K$, so
there are at most $2^{\dim K}$ of them, each needs its own light, and
$m_K(X)=V_K(X)=\#X$ for every pairwise antipodal set $X$.

\subsection*{Closures}
\begin{lemma}\label{closure}
Let $K$ be a convex body and $X\subseteq K$. The sets $X+\intr K$, $X+K$ and
$\overline X+K$ differ by null sets, so $V_K(X)$ is well defined and
$V_K(X)=V_K(\overline X)$. If \eqref{comparison} holds for $\overline X$, it
holds for $X$.
\end{lemma}
\begin{proof}
We have $X+\intr K=\overline X+\intr K$ by openness. At each point of
$\overline X+K$ outside that open set a translate of $K$ contains
the point and has its interior in the open set. Contracting an
inscribed open ball toward the point shows that it cannot be a
density point of the difference. The difference is therefore null.
The last claim follows from $m_K(X)\le m_K(\overline X)$.
\end{proof}

\subsection*{Exponential variables}
Independent exponential variables $E_1,\ldots,E_{d+1}$ of mean one, divided by their sum,
give a uniform point of $\D_d$, since their joint density depends only on the
sum. Hence \eqref{rule} gives $x$ the indices that minimize $E_i/x_i$ among
the positive coordinates of $x$. For a finite set $X$ ties have probability zero.

\section{How much area pays for one label?}\label{arealabel}

In this section and the next we prove the case of one triangle in the
following theorem. Section~\ref{productsection} gives the case of
several triangles. Theorem~\ref{random} extends it to arbitrary sets.

\begin{theorem}\label{triangle}
For a product $T$ of one or more triangles and each fixed compact
$X\subseteq T$,
\[
 \E N_T(X)\le V_T(X),
\]
with equality exactly for pairwise antipodal targets.
\end{theorem}

Write $B=\D_2$, let $X\subseteq B$ be nonempty and compact, and put
$m_h=\min_{x\in X}x_h$. For distinct $i,j,k$ let $P_i$ denote
the probability that label $i$ occurs on $X$. In the unit square
let $W_i(X)$ be the area of the union of the rectangles
\[
 [x_j,1]\times[x_k,1],\qquad x\in X.
\]
We compare the label events with these rectangles before estimating
the uncovered portions of a larger triangle.

\begin{lemma}\label{rect}
For each $i$, $P_i\le W_i(X)-m_jm_k$.
\end{lemma}
\begin{proof}
First take $X$ finite. Write $(z,r,s)=(x_i,x_j,x_k)$.
If $z=0$ throughout, the label never occurs and any one rectangle
has area $rs\ge m_jm_k$. Otherwise use the points with $z>0$.
In coordinates $(t_j/t_i,t_k/t_i)$ the event at such a point is
the upper quadrant at $(a,b)=(r/z,s/z)$. A quadrant at any
nonnegative thresholds $a,b$ has probability $1/(1+a+b)$.
Indeed in the original triangle it cuts out the triangle with
vertices $e_j,e_k$ and the point with coordinates
$(1,a,b)/(1+a+b)$ in the indicated order.

Keep one point for each distinct coordinatewise minimal threshold
pair. These quadrants have the same union as before. Order them
by strictly increasing $a$, hence strictly decreasing $b$.
The corresponding $r=a/(1+a+b)$ increase and $s=b/(1+a+b)$
decrease. The first quadrant has probability
$z=(1-r)(1-s)-rs$, saving at least $m_jm_k$ against the first
rectangle. At each later point use primes for the preceding one.
The intersection of the new quadrant with the union of all earlier
ones is its intersection with the immediately preceding quadrant,
at $(r/z,s'/z')$. Put
\[
 H=zz'+rz'+s'z=z+rz'-r'z\ge z.
\]
The increase in probability is
\[
 z-\frac{zz'}{H}
 =\frac{z}{H}\big((1-r)(s'-s)-s(r-r')\big)
 \le (1-r)(s'-s).
\]
This last expression is exactly the increase in the rectangle
union among the retained points. Restoring discarded rectangles
can only enlarge that union.

For compact $X$ take increasing finite subsets with dense union,
including witnesses to all three minima. Every strict win at
some point is eventually witnessed. The weak occurrence event
is measurable by compactness of $X$ and continuity at interior $t$.
In the ratio plane, moving strictly upward in both coordinates
turns any hit into a strict win. Thus the difference between the
weak and strict events meets each line parallel to $(1,1)$ in
at most one point. It is null by Fubini and the smooth change of
coordinates. The probabilities therefore converge, and every finite
rectangle union has area at most $W_i(X)$.
\end{proof}

\section{Three corners of the enlarged triangle}\label{corners}

We keep the notation of Section~\ref{arealabel}.
Put $\delta=1-\sum_i m_i$. For $\delta=0$ the set is a singleton
and the result is immediate. For $\delta>0$ write $X=m+\delta Y$,
where $m=(m_1,m_2,m_3)$ and $Y\subseteq B$ has minimum zero in each
coordinate. Put
\[
 A_i=1-W_i(Y),\quad A=\sum_i A_i,\qquad
 a_i=1-\max_{y\in Y}y_i,\quad Q=\sum_i a_i .
\]
The part of the square missed by the rectangles of $X$ contains
the union of the two strips below the minima $m_j,m_k$. In the
remaining part it contains a copy of the missed region for $Y$
scaled by $\delta$ and translated by $(m_j,m_k)$.
Lemma~\ref{rect} gives
\begin{equation}\label{expect}
 P_i\le 1-m_j-m_k-\delta^2 A_i,\qquad
 \E N_B(X)\le 1+2\delta-\delta^2 A.
\end{equation}

\begin{lemma}\label{miss}
We have $A\le\min(1,Q)$ and, writing $u_+=\max(u,0)$,
\[
 V_B(X)\ge(1+\delta)^2-2\delta^2 A-
               \big(\delta(2-Q)-1\big)_+^2.
\]
\end{lemma}
\begin{proof}
The region of area $A_i$ lies in the rectangle with side lengths
$1-a_j,1-a_k$ at the origin. For example, a first coordinate
at least $1-a_j$ allows use of a minimizer of coordinate $k$.
At a maximizer of coordinate $i$ we have $y_j+y_k=a_i$.
To miss its rectangle requires a first coordinate below $y_j$
or a second below $y_k$. Thus
\[
 A_i\le y_j(1-a_k)+y_k(1-a_j)
 \le a_i\max(1-a_j,1-a_k).
\]
This gives $A\le Q$. Order $a_1\ge a_2\ge a_3$. A point with
third coordinate zero gives $a_1+a_2\le1$. Hence
\begin{equation}\label{order}
 A\le(a_1+a_2)(1-a_3)+a_3(1-a_2)\le1-a_2a_3\le1 .
\end{equation}

Translate $B+X$ by $-m$ and work inside $(1+\delta)B$.
A point $w$ there is covered if and only if $w\ge\delta y$
coordinatewise for some $y\in Y$. In the corner
$w_i\ge\delta(1-a_i)$, the $i$-constraint is automatic.
Failure requires $(w_j,w_k)$ to lie in the scaled missed region
of area $\delta^2 A_i$. Indeed if one of these two coordinates
exceeds $\delta$, a minimizer of the other works.
In the two free coordinates the area of $B$ is $1/2$, so the
uncovered area ratio in this corner is at most $2\delta^2 A_i$.
Outside all three corners the numbers $\delta(1-a_i)-w_i$
are positive and sum to $\delta(2-Q)-1$. Reflection and translation
bound the remaining area ratio by the square of the positive
part of that sum. Subtracting these bounds proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{triangle} for one triangle]
For nonempty $X$ with $\delta>0$, the two estimates give
\begin{equation}\label{gap}
 V_B(X)-\E N_B(X)\ge
 \delta^2(1-A)-\big(\delta(2-Q)-1\big)_+^2\ge0.
\end{equation}
Indeed $1-A\ge(1-Q)_+$ and the positive part being squared is
at most $\delta(1-Q)_+$, since $\delta\le1$.

For $Q<1$, equality requires $Q=0$ and $\delta=1$.
Then $X$ contains all three vertices. These already use all labels
and their translates have disjoint interiors. For any further
$x\in X$, the point $t$ with $t_i=(1-x_i)/2$ is interior to $B$
and $x+t$ has all coordinates below one. An open patch of $x+B$
therefore misses all three vertex translates, giving strictness.

For $Q\ge1$, equality requires $A=1$. By \eqref{order} this forces
$a_3=0$ and $a_1+a_2=1$. Thus $e_3\in Y$, $A_3=0$, $A_1=a_1$ and
$A_2=a_2$. The two missed regions have full area in their respective
bounding rectangles. If $y\in Y$ has $y_3<1$ then $y_2=a_1$,
since $y_2<a_1$ would cover a positive area in the first bounding
rectangle. Likewise $y_1=a_2$. Such a point exists since
$\min_Y y_3=0$. Thus $Y=\{e_3,(a_2,a_1,0)\}$.

For the resulting two points $x,x'$ of $X$, the coordinatewise
minimum sums to $1-\delta$ and the maximum to $1+\delta$.
Their two translates intersect in a triangle of area ratio
$(1-\delta)^2$, by subtracting the coordinatewise maximum.
The probability of a common label is at least
$(1-\delta)/(1+\delta)$. Indeed for each shared positive $i$
the quadrant formula gives probability
\[
 \left(\sum_h\max\{x_h/x_i,x'_h/x'_i\}\right)^{-1}
 \ge\frac{\min(x_i,x'_i)}{1+\delta}
\]
for a common win at $i$. Ties at these two fixed targets have
probability zero. The expected count is two minus the common-label
probability. Since $(1-\delta)/(1+\delta)>(1-\delta)^2$ for
$0<\delta<1$, equality requires $\delta=1$, giving disjoint supports.

Conversely points with pairwise disjoint supports have disjoint
translate interiors and use one distinct label per point almost
surely. This includes the empty set and singletons.
\end{proof}

An individual draw can exceed the bound. The targets
$(1/2,1/4,1/4)$ and $(1/4,1/2,1/4)$ use distinct labels near the
barycenter of the sampling triangle, but their volume ratio is
$2-(3/4)^2=23/16$.

\section{The equality case on one simplex}\label{onesimplex}

We prove Theorem~\ref{main} for one simplex. The proof extends the argument of
\cite[Proposition 12.1]{A} by weighting the coordinates and finding
volume left unused. Put $B=\D_d$, $d\ge2$.

\subsection*{A minimal family}
Take a nonempty finite $Y\subseteq B$ minimal under inclusion for
its light count $m=m_B(Y)$. A singleton gives equality, so assume
$\#Y>1$. The supports are incomparable, since every light serving
a smaller support serves a larger one. In particular all points
are on the boundary. The minimum number of indices meeting every
support is $m$, by Section~\ref{labels}.

Order $Y$ and choose positive weights $w_j$. For each $t\in\intr B$
perform the following step $m$ times, starting with no selected indices.
Take the first $x\in Y$ whose support avoids the selected indices,
emit $t+x$, and select the first index maximizing $w_j(x_j-t_j)$.
Such a target exists until the last step inclusive. The maximum is
positive because $x$ and $t$ are distinct probability vectors.

No two emissions coincide. Indeed suppose steps $r\le s$ at $t,t'$
give $y=t+x=t'+x'$. Up to step $r-1$ the paths select the same
indices by induction. Given agreement so far, they consider the
same target $q$. On the first path the scores are
\[
 w_j(q_j-y_j)+w_j x_j .
\]
The winning index has $x_j=0$ since $x$ survives to step $r$.
Thus it is the first maximizer of the first term alone, as the
increments are nonnegative and its own is zero. The second path
gives the same choice. At step $r$ both paths now take $x$.
If $r<s$, the second path selects an index $k$ with $x'_k=0$,
yet $x_k-t'_k=x'_k-t_k<0$, a contradiction. So $r=s$, $x=x'$
and $t=t'$. These maps translate the pieces of finite Borel
partitions. Hence $V_B(Y)\ge m$.

\subsection*{A shared coordinate with unequal values}
Suppose $q_j>x_j>0$ for $q,x\in Y$. Order $q$ first and choose
$h\ne j$ in $\supp x$, possible since $x_j<1$. The point
$y_0=x+e_h$ lies outside all translates other than $x+B$ by
incomparability. Since $(y_0)_j=x_j<q_j$, taking $w_j$ large
enough and all other weights one makes $j$ the unique maximizer
of $w_l(q_l-y_l)$ at $y=y_0$. Both properties persist on a
relatively open patch of $x+\intr B$ near $y_0$.
No first step reaches this patch, and a later emission there
would require $x_j=0$ by the preceding reconstruction of the
first index. This unused patch gives $V_B(Y)>m$.

\subsection*{A single positive value in each used coordinate}
In the other case, at fixed $t\in\intr B$ say that $p$ reaches
$q$ if $t-p$ illuminates $q$. This relation is reflexive and
transitive. Indeed if $p$ reaches $q$ and $q$ reaches $r$, then
at each coordinate with $r_h=0$ we have $t_h>q_h$. When $q_h>0$
we have $p_h\le q_h$ by the single positive value assumption.
When $q_h=0$ we have $t_h>p_h$ since $p$ reaches $q$.
In both cases $t-p$ illuminates $r$.

Keep every $p$ reached by no earlier target, and emit $t+p$.
The retained targets reach all of $Y$ by transitivity, giving
at least $m$ outputs. These piecewise translations again have
disjoint images. If $t+p=t'+q$ with $q$ earlier, then
$p+(t-q)=t'\in\intr B$, so $p$ was not kept at $t$.
If the same target occurs, the inputs already agree.

If two distinct targets $q,p$ have a common light $v$, order them
first and second. For small $\epsilon>0$ put $t=p+\epsilon v$.
Then $p$ reaches $q$, but $q$ misses $p$ since some $h$ satisfies
$q_h>0=p_h$ and $t_h<q_h$. These strict tests persist on an open
set of interior inputs. There $p$ is retained and reaches all
targets that $q$ reaches. The retained targets other than $q$
therefore suffice, giving at least $m+1$ outputs on that set.
This proves strictness whenever $Y$ has a compatible pair.

\subsection*{Arbitrary targets}
For any nonempty $X\subseteq B$ one representative per support
preserves $m_B(X)$. Reduce further to a minimal family $Y$.
Equality requires its supports to be pairwise disjoint. If
$z\in X\setminus Y$, choose for each $y\in Y$ a coordinate
$h(y)$ with $y_{h(y)}>z_{h(y)}$. These indices are distinct.
There is a positive probability vector $t$ satisfying
\[
 t_{h(y)}<y_{h(y)}-z_{h(y)}\qquad(y\in Y).
\]
If any index is unused, give it nearly all the mass.
Otherwise $Y$ consists of all the vertices, and the upper bounds
sum to $d>1$, so take $t$ proportional to them.
Thus $z+t$ has an open neighborhood in $z+B$ outside $Y+B$,
ruling out equality. Conversely pairwise antipodal points require
separate lights and have disjoint translate interiors. Such a set
is finite since all translates lie in $2B$. This proves
Theorem~\ref{main} for a single simplex, including the empty set.
For $d=1$ the two endpoints and any further point show why the
same equality description fails.

\section{Products and equality between fibers}\label{productsection}

By Lemma~\ref{closure} it suffices to prove \eqref{comparison} for compact sets.
We give the integration argument in a form also useful for finite
domains. Suppose that the second factor $B$ has a random assignment
of finitely many labels with a common light for each label and
with the expected count bound on compact subsets of the allowed
domain. We use either the labels \eqref{rule} on triangles and their finite products or
a finite domain with measurable label events. The parameter $t$ in
\eqref{rule} ranges over the open simplex. Membership of a target
in a label is closed relative to this parameter domain, since we
include ties. The same holds for label tuples.

Let $X\subseteq A\times B$ be compact with allowed projections.
For fixed randomness in $B$ let $Y_l$ be the projection on $A$ of
all targets whose $B$-coordinate gets label $l$. These are compact.
If $A$ satisfies the comparison for these projections, then
\begin{equation}\label{fiber}
 m_{A\times B}(X)\le \sum_l m_A(Y_l)\le \sum_l V_A(Y_l).
\end{equation}
For each $l$ append its common light to the directions serving
$Y_l$, shortening steps as needed. Alternatively, if $A$ itself
has an independent assignment, use label pairs. The conditional
expected count of pairs is at most the same last sum, by applying
the expected count bound separately to each $Y_l$.

For fixed $u$ in the affine span of $A+A$ put
\[
 R_u=\{b:(a,b)\in X\text{ for some }a\text{ with }u-a\in A\}.
\]
This set is compact. The number of sets $A+Y_l$ containing $u$
is exactly the number of labels meeting $R_u$. Thus
\begin{equation}\label{integral}
 \E\sum_l V_A(Y_l)
 =\frac1{|A|}\int \E N_B(R_u)\,du
 \le\frac1{|A|}\int V_B(R_u)\,du= V_{A\times B}(X).
\end{equation}
The last identity uses the slice $R_u+B$ of the sum. The events
involving a label and a witness in $X$ are measurable by projection
with the compact witness variable and closed tests, or by finite
unions for the finite domains. This justifies the integrals,
including those for pairs. We never need measurability of the
minimum in \eqref{fiber}.

If two compatible targets $(a,b),(a',b')$ satisfy $b\ne b'$,
their projections in each factor are compatible, by Section~\ref{labels}.
On the nonempty open intersection
$(a+\intr A)\cap(a'+\intr A)$, the set $R_u$ contains both $b,b'$.
If the expected count in $B$ is strict on sets containing such
a pair, \eqref{integral} is strict.

\begin{proof}[Proof of Theorem~\ref{triangle} for products]
Iterate \eqref{integral} with independent labels, starting from
Section~\ref{corners}. If two distinct compatible targets occur, choose as
last factor a triangle on which they differ. The preceding strictness
argument applies. Conversely a pairwise antipodal family is finite
by disjointness of translate interiors. Its points have distinct
labels, one per point almost surely, giving equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{adjoin}]
Use \eqref{fiber} and \eqref{integral} with $B=T$ and
Theorem~\ref{triangle}, then Lemma~\ref{closure}.
A compatible pair with different $T$-coordinates persists on
taking closure, so it forces strictness for the original family too.

Now assume antipodality across distinct fibers. Choosing one target
per fiber shows there are finitely many nonempty fibers, again by
volume. No light can serve two such fibers. Within each fiber the
cost is exactly $m_A(X_b)$ by projection and concatenation.
The corresponding translated unions $(A+X_b)\times(T+b)$ are
disjoint up to null sets, since their open sums are disjoint and
each differs from its open sum by a null set. Thus
\[
 m_K(X)=\sum_b m_A(X_b),\qquad V_K(X)=\sum_b V_A(X_b)
\]
with the sums over nonempty fibers. The comparison on each fiber
follows by Lemma~\ref{closure}. This proves both directions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For several factors take the possibly higher-dimensional simplex
as $A$, choosing any one if all are triangles. By Section~\ref{onesimplex}, equality
within each fiber means pairwise antipodality there, equivalent to
antipodality in the product for pairs with the same $T$-coordinate.
Theorem~\ref{adjoin} gives the conclusion.
\end{proof}

\section{Supports meeting in at most one coordinate}\label{starsection}

Let $B=\D_d$, $d\ge2$. We use the labels \eqref{rule}. The next lemma is a
special case of Theorem~\ref{edge}. We need it first, in the proof for merged coordinates,
and its proof is a model for the longer argument in Section~\ref{edges}.
\begin{lemma}\label{stars}
If any two distinct targets in $X\subseteq B$ have at most one
positive coordinate in common, then $\E N_B(X)\le V_B(X)$,
with equality exactly for pairwise disjoint supports.
\end{lemma}
\begin{proof}
The set is finite, since each support occurs at most once.
Write $X_i=\{x\in X:x_i>0\}$ and let $P_i$ be the probability
of seeing label $i$. At almost every output $y$ the targets
with $y\in B+x$ have pairwise intersecting supports. Indeed one
can discard all translate boundaries. Write $\nu$ for their number
and $\nu_i$ for their number in $X_i$. Then
$(\nu-1)_+\le\sum_i(\nu_i-1)_+$, since when $\nu>0$ each target
other than a fixed one shares some coordinate with that one.
Integration gives
\[
 \#X-V_B(X)\le\sum_i\big(\#X_i-V_B(X_i)\big).
\]
Since $\sum_i\sum_{x\in X_i} x_i=\#X$, it suffices to prove
for each nonempty $X_i$ that
\begin{equation}\label{star}
 V_B(X_i)\ge\sum_{x\in X_i}(1-x_i)+P_i,
\end{equation}
strictly for $\#X_i\ge2$. Here $\#X_i-\sum_{x\in X_i}(1-x_i)=\sum_{x\in X_i}x_i$, and
the numbers $P_i$ sum to $\E N_B(X)$.

Order $X_i=\{x^1,\ldots,x^n\}$ by increasing $a_j=1-x^j_i$,
allowing ties, and put $b_j=1-a_j$. The sets
$B_j=\supp x^j\setminus\{i\}$ are disjoint. Only $B_1$ may be
empty. Thus $n\le d$ if $a_1>0$ and $n\le d+1$ otherwise.

\smallskip\noindent\textit{Probability increments.}
Let $P(k)$ denote the probability of seeing $i$ among the first
$k$ targets. Use the exponential variables of Section~\ref{labels}.
Conditional on the variable at $i$ being $s$, the probability
that target $j$ uses $i$ is $\exp(-s a_j/b_j)$ by the coordinate
thresholds. These events are conditionally independent by
disjointness of the $B_j$. Hence $P(1)=b_1$, and if $a_1=0$
then $P(k)=1$ throughout. Otherwise for $k\ge2$ put
$a=a_k$, $b=b_k$. Substituting $s=bt$ gives
\begin{align*}
 P(k)-P(k-1)
 &=\int_0^\infty e^{-s/b}\prod_{j<k}(1-e^{-s a_j/b_j})\,ds\\
 &\le b\int_0^\infty e^{-t}(1-e^{-a t})^{k-1}\,dt
 =b\prod_{l=1}^{k-1}\frac{la}{1+la}
 < b(1-b^{k-1})^{k-1}.
\end{align*}
For the equality substitute $u=e^{-at}$ and integrate by parts
repeatedly. Each factor is at most $(k-1)a/(1+(k-1)a)$,
strictly below $1-b^{k-1}$ because
$(1-a)^{k-1}(1+(k-1)a)<1$.

\smallskip\noindent\textit{Volume increments.}
Add the translates in reverse order. At $x^l+t$ with $t$ uniform
in $B$, the translate of $x^j$, $j>l$, covers the point precisely
when $t_h\ge x^j_h$ for all $h\in B_j$. The condition at $i$
is automatic. For any subset $J$ of these later indices the joint
probability of coverage is $(1-\sum_{j\in J}a_j)_+^d$,
by subtracting the disjoint coordinate requirements.
Thus by inclusion and exclusion the increment at $l$ equals
the probability that $n-l$ distinct specified coordinates of a
uniform point are respectively below $a_j$ for $j>l$.
There are at most $d$ such tests.

Reveal the specified coordinates in decreasing order of $j$.
Each is the remaining mass times an independent fraction with
upper tail $(1-u)^{d-n+j}$ for $0\le u\le1$. Indeed after revealing
a coordinate, the remaining proportions are again uniform on their
simplex, independently of that coordinate, by parallel slicing.
The actual coordinate is at most the fraction, so
\[
 V_B(X_i)\ge \sum_{l=1}^n\prod_{j>l}(1-b_j^{d-n+j}).
\]
Put $\eta=0$ for $a_1>0$ and $\eta=1$ otherwise. Lowering the
exponents to $j-\eta$ gives the lower bound $S_n$, where
\[
 S_1=1,\qquad S_k=1+(1-b_k^{k-\eta})S_{k-1}.
\]

\smallskip\noindent\textit{Comparison.}
For $k\ge2$ let $h=k-1-\eta$, again writing $a=a_k$, $b=b_k$.
For $2\le j<k$ we have $b_j\ge b$ and $j-\eta\le h$. Therefore
\[
 S_{k-1}\le\sum_{r=0}^{k-2}(1-b^h)^r,\qquad
 S_k-S_{k-1}-a=b-b^{h+1}S_{k-1}
 \ge b(1-b^h)^{k-1}.
\]
Here the sum begins with $1$ also when $h=0$.
For $\eta=0$ this exceeds the probability increment.
For $\eta=1$ the probability increment vanishes and the
comparison is strict for $k\ge3$. Since $S_1=a_1+P(1)$, this
proves \eqref{star} with the required strictness except possibly
for $\eta=1$, $n=2$. In that case the original exponent gives
$V_B(X_i)=2-b_2^d>1+a_2$. Conversely disjoint supports give
distinct labels almost surely and disjoint translate interiors.
\end{proof}

\section{Merging and lifting labels}\label{mergesection}

Recall the merging of coordinates from Section~\ref{intro}.

\begin{lemma}\label{merge}
If $\pi$ adds two coordinates in $\D_d$, $d\ge2$, then for
finite $X\subseteq\D_d$,
\[
 V_{\D_d}(X)\ge V_{\D_{d-1}}(\pi X).
\]
The inequality is strict if $X$ contains two distinct compatible points.
\end{lemma}
\begin{proof}
Call the two coordinates $i,j$. Fix all other output coordinates
$u_l$. A translate at $x$ contributes to the section in coordinate
$j$ an interval with left endpoint $x_j$ and length
\[
 1-\sum_{l\ne i,j}(u_l-x_l)
\]
if this is nonnegative and $u_l\ge x_l$ for all those $l$.
Otherwise it contributes nothing. This follows by eliminating
coordinate $i$ using the sum two. Moving all mass at $j$ in each
target to $i$ aligns the intervals at zero, preserving their lengths
and thus weakly decreasing the length of their union. The Jacobian
in these coordinates is constant. Integrate to compare with the
aligned family.

Write $Z=\pi X$ and $D=\D_{d-1}$ in the remaining coordinates.
Slicing the aligned family at coordinate $j$ equal to $1-s$ gives
the normalized volume
\[
 \int_0^1 d\,s^{d-1}\,\frac{|Z+sD|}{|sD|}\,ds.
\]
Indeed the section of the body there is $sD$ in the remaining
coordinates. For $s>0$ the ratio is nonincreasing in $s$.
Expose the centers in any order. The portion of $z+sD$ covered
earlier is the fraction of $t\in D$ such that
$t+(z-z')/s\in D$ for some earlier $z'$. This condition persists
as $s$ increases, by convexity. Each normalized increment is thus
nonincreasing. This proves the weak inequality.

If two distinct aligned points are compatible, put them first.
They have positive overlap at $s=1$ and none for sufficiently
small $s$, so integration gives strictness. Otherwise all distinct
aligned points have disjoint supports. A compatible original pair
must then collapse to one point, since a shared positive coordinate
remains shared. Take one original point per aligned point, using
one member of the pair. Their translates have disjoint interiors.
The other member adds positive volume outside its partner's
translate, since a bounded convex body cannot contain a distinct
translate of itself and is the closure of its interior. Its translate
has zero overlap volume with all other representatives. Thus the
original ratio exceeds $\# Z=V_D(Z)$ in this case as well.
\end{proof}

\begin{lemma}\label{mergedlabels}
Let $S\subseteq\D_d$, $d\ge2$, be nonempty, let $\pi$ be a merging of
the coordinates on $S$ as in condition \ref{condmerge} of
Theorem~\ref{restricted}, and let $S'\subseteq S$ be finite and nonempty.
Then one can assign to each $x\in S'$ random labels in $\supp x$ such that
for every fixed $Z\subseteq S'$ the expected number of labels on $Z$ is at most
$V_{\D_d}(Z)$, strictly if $Z$ contains two distinct compatible points.
\end{lemma}
\begin{proof}
If there is only one representative, it is a positive coordinate of every
point of $S$. Give all points of $S'$ this label. A single point has volume ratio one, and
a further distinct translate adds positive volume.

Now let there be at least two representatives. On the merged simplex use the
labels \eqref{rule}, with Theorem~\ref{triangle} for three representatives and Lemma~\ref{stars}
for more. With two representatives use a uniform threshold on
the first coordinate of the interval. Give a point label one when
the threshold is less than its first coordinate and label two
otherwise, taking thresholds in $(0,1)$. For any nonempty finite
subset the expected count is one plus the range of the first
coordinate, exactly the volume ratio.

In each block the merged coordinate is positive exactly when
the representative coordinate is positive. Lift each label to
the representative of its block in the original simplex.
The expected count on any subset of $S'$ is bounded by its original
volume ratio by successive applications of Lemma~\ref{merge}.
For a subset containing distinct compatible points this is strict,
by the first merge when there is one, or by Theorem~\ref{triangle} or
Lemma~\ref{stars} otherwise.
\end{proof}

\section{Volume and coordinate maxima}\label{maximasection}

In this section we prove Theorem~\ref{maxima} and refine it. All costs and suprema of
nonnegative quantities on the empty family are taken to be zero.
Recall that $M(X)=\sum_i\sup_{x\in X}x_i$ for $X\subseteq\D_d$.

For a finite nonempty set $X$ and an ordering $x^1,\ldots,x^n$ of
its points charge the first point one unit and each later point its
least total variation distance to an earlier point. Let
\[
 L(X)=1+\E\sum_{k=2}^n\min_{j<k}\rho(x^k,x^j),\qquad
 \rho(x,z)=\tfrac12\sum_i|x_i-z_i|,
\]
where the order is uniform.
\begin{theorem}\label{distance}
If $1\le\#X\le d+1$ in $\D_d$, then
\[
 V_{\D_d}(X)\ge L(X)\ge M(X).
\]
The first inequality is strict when $d\ge2$ and there is a
distinct compatible pair.
\end{theorem}

We also give a product form. Write $K=\prod_{l=1}^h\D_{d_l}$
with all $d_l\ge1$ and $x=(x^1,\ldots,x^h)$ in product coordinates.
For a tuple $i=(i_1,\ldots,i_h)$ of coordinate indices put
\[
 B_i(x)=\prod_{l=1}^h[0,x^l_{i_l}],\quad
 J(X)=\sum_i\left|\bigcup_{x\in X} B_i(x)\right|,\quad
 W(X)=\sum_i\sup_{x\in X}\prod_{l=1}^h x^l_{i_l}.
\]
Here $x^l$ is the component of $x$ in the $l$-th factor, and the box volumes are $h$-dimensional.
\begin{theorem}\label{boxes}
For every $X\subseteq K$ we have $V_K(X)\ge J(X)\ge W(X)$.
The first inequality is strict if a compatible pair differs in
a factor of dimension at least two. If distinct targets are pairwise
incompatible, all three quantities equal $\#X$.
\end{theorem}

One tuple $i$ serves exactly the
targets positive in all its chosen entries, by decreasing each
chosen coordinate at speed $d_l$ and increasing the others at
speed one. Any light serves only a subset of such a class, by
choosing a negative entry of each nonzero component. A zero
component serves only interior projections, where any entry works.

A fractional illumination, or fractional cover, gives nonnegative weights to tuples, with
weight at least one in total on the tuples serving each target.
There are only finitely many tuples and support patterns.
\begin{corollary}\label{fractional}
The tuple weights $\sup_{x\in X}\prod_l x^l_{i_l}$ give a fractional
illumination of total cost at most $V_K(X)$. If a minimum-cost fractional
cover can be chosen with integer weights then $m_K(X)\le V_K(X)$.
\end{corollary}
\begin{proof}
The weights on tuples serving a given point sum to at least one,
since the products at that point sum to one. Integral weights may
be replaced by their indicators of positivity without losing coverage.
\end{proof}

An integer cost alone is insufficient for this rounding inference.
For the six edge midpoints of a tetrahedron every pair of coordinate
weights must sum to at least one. Adding the six constraints gives
total weight at least two, attained by four halves. Three actual
directions are necessary and sufficient, since omitting two indices
misses the midpoint of their edge.

\subsection*{Separating coordinate requirements}

Write $a_+=\max(a,0)$. We first establish an inclusion and exclusion
inequality in which the common parts of several requirements are
encoded by subset weights.
\begin{lemma}\label{split}
Let $e\ge1$ be an integer, $\#I\le e+1$, with weights $w_T\ge0$
on all nonempty $T\subseteq I$. Put
\[
 c(S)=\sum_{T:T\cap S\ne\varnothing}w_T,\qquad
 F_e(w)=\sum_{S\subseteq I}(-1)^{\#S}(1-c(S))_+^e.
\]
Then $F_e(w)\ge0$. It cannot increase on removing mass $h\le w_T$,
$h\ge0$, from a nonsingleton $T$ and adding $h$ to \emph{each}
of $\{i\}$ and $T\setminus\{i\}$, where $i\in T$.
\end{lemma}
\begin{proof}
The move preserves each $c(\{j\})$. With only singleton weights,
$F_e$ is the probability that specified distinct coordinates of
a uniform point in $\D_e$ are all below their respective weights.
Indeed the probability of meeting all lower thresholds for $S$
is $(1-c(S))_+^e$ by translation and scaling. Therefore once we
prove the assertion about the move, nonnegativity follows by
splitting off singletons repeatedly.

For $e=1$ only the positive pair term can change and it can only
decrease. Now take $e\ge2$ and induct. As $h$ increases, $c(S)$
increases at rate one if $i\in S$ and $S$ meets $T\setminus\{i\}$.
Otherwise it stays constant. Order $T\setminus\{i\}$ and group
the changing terms by the first member $j$ of this ordered list
belonging to $S$. Each $S$ in this group consists of $i,j$ and an
arbitrary subset $H$ of the remaining indices other than the
excluded predecessors of $j$. At any stage
\[
 c(S)=c(\{i,j\})+c'(H),
\]
where $c'$ uses the weights on sets disjoint from $\{i,j\}$,
intersecting these sets with the free indices, adding weights
with identical intersections and ignoring empty intersections.
Write $w'$ for these restricted weights and $r=1-c(\{i,j\})$.
The contribution of this group to the derivative of $F_e$ is
zero for $r\le0$. For $r>0$ it is
\[
 -e r^{e-1} F_{e-1}(w'/r).
\]
Indeed the forced pair leaves the parity unchanged. There are
at most $e-1$ free indices, so induction gives the sign.
\end{proof}

Fix $x\in\D_d$ and $m\le d$ other points $z^1,\ldots,z^m$ in
any order. Put $\delta_j=\rho(x,z^j)$ and $p_j=1-\delta_j$.
For uniform $t\in\D_d$ let $U_k$ be the probability that
$x+t$ avoids all of $z^1+\D_d,\ldots,z^k+\D_d$.

\begin{lemma}\label{prefix}
For $0\le k\le m$ we have
\[
 U_k\ge B_k:=\prod_{j=1}^k(1-p_j^{d-j+1}).
\]
\end{lemma}
\begin{proof}
The $j$-th translate covers $x+t$ exactly when
$t_l\ge v_l^j=(z_l^j-x_l)_+$ for all $l$. Give each nonempty
subset $T$ of the first $k$ indices the weight
\[
 w_T=\sum_l\left|\{u>0:\{j\le k:v_l^j\ge u\}=T\}\right|.
\]
For any nonempty $S$ among those indices,
$c(S)=\sum_l\max_{j\in S}v_l^j$. In particular $c(\{j\})=\delta_j$.
The probability of coverage by every translate in $S$ is
$(1-c(S))_+^d$. Hence $U_k=F_d(w)$.
By Lemma~\ref{split}, splitting down to singleton weights bounds
$U_k$ below by the probability that $k$ distinct coordinates of
a uniform point are respectively below $\delta_1,\ldots,\delta_k$.

Reveal those coordinates in order. At step $j$ the fraction of
the remaining mass taken by the next coordinate has upper tail
$(1-u)^{d-j+1}$ for $0\le u\le1$. These fractions are independent,
since after each revelation the remaining proportions are uniform
on their simplex by parallel slicing. Each coordinate is bounded
by its own fraction, giving the product lower bound.
\end{proof}

\begin{lemma}\label{scalar}
Let $0\le q_j\le1$ satisfy, for each $j$ and $1\le h\le m$,
\begin{equation}\label{test}
 q_j\ge \frac{h p_j^{d-m+h}}{1+(h-1)p_j^{d-m+h}}.
\end{equation}
Then
\[
 \sum_{k=1}^m B_k\ge \sum_{k=1}^m(1-\max_{j\le k}q_j),
\]
strictly if \eqref{test} is strict for $j=1,h=m$ with $m\ge1$.
\end{lemma}
\begin{proof}
Induct from the empty list. Put $p=p_1$, $q=q_1$ and
$s_k=\max_{2\le j\le k}q_j$ for $k\ge2$.
Factor $1-p^d$ out of the left sum and apply induction to the
suffix in dimension $d-1$ when $m\ge2$. The tests for that suffix
hold because $d-m$ is unchanged. The difference is at least
\[
 q+\sum_{k=2}^m(q-s_k)_+
 -p^d\left(1+\sum_{k=2}^m(1-s_k)\right)
 \ \ge\ q-p^d(1+(m-1)(1-q)).
\]
Each term involving $s_k$ is minimized at $s_k=q$.
The last bound is nonnegative by \eqref{test} with $j=1,h=m$,
with the stated strictness.
\end{proof}

\subsection*{Distances and products}

\begin{proof}[Proof of Theorem~\ref{distance}]
Take $m=n-1\le d$ and $q_j=p_j$.
For $0<p_j<1$ and $e=d-m+h\ge h$ the inequality
\[
 p_j^{1-e}\ge 1+(h-1)(1-p_j)
\]
gives \eqref{test}, strictly for $e>1$ by strict convexity.
The endpoints satisfy the test directly.

Fix $x\in X$. Deleting $x$ from a uniform order leaves the other
points in uniform order $z^1,\ldots,z^m$, independently of the
uniform insertion position $k+1$ of $x$. Conditional on the other
points' order, the expected new volume in simplex units contributed
when $x$ is inserted equals the mean of $U_k$ for $0\le k\le m$.
By Lemmas~\ref{prefix} and \ref{scalar}, including $U_0=B_0=1$,
this dominates the conditional mean distance cost of $x$.
If a distinct compatible point exists, it can appear first among
the other points with positive probability and then $0<p_1<1$.
For $d\ge2$ this gives strictness at $h=m$. Summing over $x$
proves the first inequality and its strictness assertion.

In any order, the first point adds one to $M$. Each subsequent
point $x$ adds at most $\sum_i(x_i-z_i)_+=\rho(x,z)$ for every
earlier $z$. This proves the second inequality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{maxima}]
For an interval the union ratio and sum of suprema both equal
one plus the coordinate range for a nonempty set.
Otherwise use Lemma~\ref{closure} and assume $X$ compact and nonempty.
Take one maximizer of each coordinate, forming a set $Y$ of size
at most $d+1$. Theorem~\ref{distance} gives
$V_{\D_d}(X)\ge V_{\D_d}(Y)\ge M(Y)=M(X)$.
Equality requires disjoint supports in $Y$.

Any further point $z$ then adds positive volume. Indeed, for each
$y\in Y$ choose an index $i(y)$ with $y_{i(y)}>z_{i(y)}$.
These indices are distinct. Choose $t\in\intr\D_d$ with
$t_{i(y)}<y_{i(y)}-z_{i(y)}$. If some index is unused put nearly
all mass there. Otherwise $Y$ consists of all vertices and the
upper bounds sum to $d>1$, so take $t$ proportional to them.
An open patch around $z+t$ in $z+\D_d$ misses every translate
by $Y$. This proves necessity, including for the original set.
Disjoint supports give equality directly.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{boxes}]
First suppose $X$ compact. The case $h=1$ is
Theorem~\ref{maxima}. Write $K=A\times D$ with $D$ the last simplex
and write $J_A$ for the box sum in the remaining factors.
For $u$ in the affine span of $A+A$, $0\le t\le1$ and a coordinate
$j$ of $D$ let
\[
 R_u=\{b:\exists(a,b)\in X,\ u-a\in A\},\quad
 Y(j,t)=\{a:\exists(a,b)\in X,\ b_j\ge t\}.
\]
The slice of $K+X$ at $u$ is $D+R_u$. Theorem~\ref{maxima}
bounds its volume ratio below by the sum over $j$ of the integrals
of $\mathbf{1}_{\{u\in A+Y(j,t)\}}$ in $t$. Hence
\[
 V_K(X)\ge\sum_j\int_0^1 V_A(Y(j,t))\,dt
 \ge\sum_j\int_0^1 J_A(Y(j,t))\,dt=J(X).
\]
The second inequality uses induction. The last equality slices
each union of boxes at its last threshold $t$. All witnesses
range over compact sets with closed tests, giving measurability.
For a compatible pair differing in a factor of dimension at least
two take that factor last. The other two projected translates
overlap on an open set. There $R_u$ contains distinct compatible
points and the first inequality is strict.

For arbitrary $X$ the box union at each tuple has unchanged volume
on taking closure of $X$. Indeed the compact enlarged union can
differ only at points admitting no positive step in the all-ones
direction inside it, since a strictly dominating box endpoint
can be approximated by original endpoints. These possible exceptions
form a Borel set by testing positive rational steps, and meet each
line of that direction in at most one point by downward closure
in the cube. Fubini and completeness give the claim. A compatible
pair persists on closure. The bound $J\ge W$ follows by considering
individual boxes. Pairwise incompatible targets have disjoint
positive tuple supports and disjoint translate interiors, giving
equality.
\end{proof}

The box sum can improve on $W$. In two triangles take
$u=(3/4,1/4,0)$, $v=(1/4,3/4,0)$ and $X=\{(u,v),(v,u)\}$.
At tuple $(1,1)$ both boxes have area $3/16$ but their union
has area $5/16$. On the other hand, even $J$ can be less than
$m_K(X)$, as for the three edge midpoints of one triangle where
$J=3/2$ and two directions are necessary.

\section{Assignments on every subset of a finite family}\label{assignments}

Let $S\subseteq\D_d$ be finite. We seek a random assignment of
one index in $\supp x$ to each $x\in S$ such that the number $N(X)$
of distinct indices used on each fixed $X\subseteq S$ satisfies
\[
 \E N(X)\le V_{\D_d}(X).
\]
The same assignment must work in expectation for each subset.

\subsection{Exact covers by upper level sets}

For each index $i$ write $h_{i1}<\cdots<h_{ir_i}$ for its distinct
positive values on $S$, and set $h_{i0}=0$.
Form the zero-one matrix $H$ with rows $x\in S$ and columns
the indicators of
\[
 U_{ij}=\{x\in S:x_i\ge h_{ij}\},\qquad
 \lambda_{ij}=h_{ij}-h_{i,j-1}\quad (1\le j\le r_i).
\]
Then $H\lambda=\mathbf 1$.

\begin{lemma}\label{exact}
There is an assignment with marginal probabilities $x_i$ at each
$x$ and $\E N(X)=M(X)$ on every subset if and only if
$\lambda$ is a convex combination of nonnegative integral solutions
of $Hz=\mathbf 1$.
\end{lemma}
\begin{proof}
Each such solution selects disjoint nonempty sets covering $S$ exactly
once, using at most one set per index by nesting. Draw a solution
according to the combination and give each point the index of its
selected set. The probability that $i$ occurs on $X$ is the sum of
$\lambda_{ij}$ over the sets meeting $X$, namely $\max_{x\in X}x_i$
for nonempty $X$. This proves both assertions, using singletons
for the marginals.

Conversely each index occurs on a pair with probability at least
the larger marginal. Equality of the sums forces equality at every
index. Thus whenever $x$ receives $i$, every $y$ with $y_i\ge x_i$
also receives $i$ almost surely. The list is finite, so these
implications hold simultaneously almost surely. Each used index
class is an upper level set. These sets form an exact cover, and
subtracting successive marginals gives the probability $\lambda_{ij}$
of selecting each column.
\end{proof}

\begin{lemma}\label{cycle}
Under condition \ref{condcycle} of Theorem~\ref{restricted}, $H$ is totally
unimodular and the assignment in Lemma~\ref{exact} exists.
\end{lemma}
\begin{proof}
Choose any subset of rows. For each $i$ order the chosen rows
positive at $i$ by decreasing value there, breaking ties arbitrarily.
Pair the first with the second, the third with the fourth and so on.
The graph of all these pairs on the chosen rows is bipartite.
Otherwise a simple odd cycle lifts to a closed trail in the incidence
graph by inserting the coordinate of each pair. No incidence edge
repeats, since a row is paired at most once per coordinate.
Decomposing the trail into edge-disjoint simple cycles contradicts
its length being two modulo four.

Give the two sides opposite signs. Each column is a prefix in the
associated order on the chosen rows, so its signed sum has absolute
value at most one. We recall the sufficient direction of the
criterion of Ghouila-Houri \cite{GH}. For a nonsingular square submatrix, induct
on its size to show the absolute determinant is one, the first case
being immediate. The cofactor vector of the first column has
entries $0,\pm1$ by induction. Every other column is orthogonal
to that vector and therefore has an even number of ones on its
support. Sign this support as above, putting zeros elsewhere.
By parity the new vector is also orthogonal to the other columns.
It agrees up to sign with the cofactor vector, since their common
orthogonal space is one-dimensional and their nonzero entries have
absolute value one. Pairing with the first column proves the claim.

For any such totally unimodular matrix $H$, if the positive columns
of a nonnegative solution of $Hz=\mathbf 1$ are dependent, move in
the two directions of a dependence to the endpoints preserving
nonnegativity. Both exist since columns are nonempty and a dependence
uses both signs. The original solution is a mixture of the endpoints,
each with fewer positive entries. Once the positive columns are
independent, a nonsingular square minor on them has determinant
$\pm1$, giving integer entries by Cramer's rule. Apply this procedure
to $\lambda$.
\end{proof}

For example, condition \ref{condcycle} holds for arbitrary subsets of the
vertices and edges of a simplex when the graph of occupied open
edges is bipartite. Indeed a simple incidence cycle passes through
distinct coordinates and distinct targets on occupied edges.
Its number of coordinate vertices must be even by bipartiteness,
so its length is divisible by four.

There is a related test for the whole product on a finite set.
In each tuple's copy of the unit cube, divide the union of boxes
into parts according to the set of targets covering a point.
Keep the positive-volume parts. Take their incidences as columns and
their volumes as weights. Again the matrix times the weights is the
all-ones vector. If these weights are a mixture of integral exact
covers, in particular if this matrix is totally unimodular, select
a cover at random and use the tuple of each chosen part.
Positive volume guarantees all required entries are positive.
The expected number of selected parts meeting a subset $X$ is
$J(X)$, defined in Section~\ref{maximasection}. Combining parts with the same tuple can only reduce the count.

\subsection{A bounded number of compatible points}

Use independent mean-one exponential variables $E_i$ and give
$x$ the index minimizing $E_i/x_i$ among positive coordinates.
Ties on the finite family are null and may be broken by index.
For two points $x,z$ put $p=1-\rho(x,z)$, with $\rho$ as in Section~\ref{maximasection}.
The probability $q$ of agreement in this coupling is
\begin{equation}\label{agreement}
 q=\sum_{i:x_i z_i>0}
 \left(\sum_l \max\{x_l/x_i,z_l/z_i\}\right)^{-1}
 \ \ge\ \frac{p}{2-p}.
\end{equation}
This is the calculation for Coupling~II in \cite[Proposition~6]{AS}. Indeed conditional on $E_i=s$,
each $E_l$, $l\ne i$, must be at least $s$ times the indicated
maximum for a joint win at $i$. Integrating gives the formula.
The denominator is at most $(2-p)/\min(x_i,z_i)$ by summing
coordinatewise maxima. The sum of the minima is $p$.

\begin{lemma}\label{degree}
Let $d\ge2$. Under condition \ref{conddegree} of Theorem~\ref{restricted}, the
assignment by exponential variables just described satisfies $\E N(X)\le
V_{\D_d}(X)$ for every $X\subseteq S$, strictly whenever $X$
contains a distinct compatible pair.
\end{lemma}
\begin{proof}
Insert the points of $X$ in an independent uniform order. For each
$x$ keep only the $m$ other points of $X$ that are compatible with $x$. The remaining points
cannot share its label or overlap its translate in positive volume.
Condition on the order of these $m$ points. The position of $x$ among
them is uniform. For each of them use $p_j,q_j$ as in
\eqref{agreement}. Given that $k\ge1$ of them precede $x$, the
probability of a new label is at most $1-\max_{j\le k}q_j$.

For $h\le m$ with $h\ge1$ the exponent $e=d-m+h$ is at least
$2h$. For $0<p<1$ strict convexity gives
\[
 p^{1-e}>1+(2h-1)(1-p),\qquad
 \frac{p}{2-p}>\frac{h p^e}{1+(h-1)p^e}.
\]
Thus all the tests \eqref{test} hold strictly. Lemmas~\ref{prefix}
and \ref{scalar} show that the mean volume increment dominates
the probability of a new label, strictly if $m>0$. The initial
position contributes one to both comparisons. Summing proves
the result.
\end{proof}

\section{Several points on one edge}\label{edges}

In this section we prove Theorem~\ref{edge} for finite sets, up to two
estimates that are in Appendices~\ref{highstars} and~\ref{tetrahedron}.
Lemma~\ref{stars} allows at most one point per open edge and
includes a volume estimate at each coordinate. With several points on an
edge we estimate the volume at its two ends together.

For $d=1$ the label is given by a uniform threshold on the segment,
so both sides are one plus the range for a nonempty set, regardless
of endpoint inclusion. For $d=2$ we use the stronger result for a
whole triangle, Theorem~\ref{triangle}, on compact sets, extending to
arbitrary sets in Section~\ref{final}. Work first with finite $X$
and $d\ge3$, writing $V=V_{\D_d}$.

On each occupied open edge keep only its two extreme targets along
the edge, or the one point if there is only one. This preserves the
occurrence of every label, by monotonicity along that edge. It
preserves the existence of distinct targets with intersecting supports
and can only decrease the volume. Use $X$ for the reduced family.

Let $X_i$ be the star of points having positive $i$-th coordinate,
and let $X_S$ hereafter denote the group with support exactly $S$
when $S$ is a set of indices. Then
\begin{equation}\label{starsum}
 V(X)\ge\sum_i V(X_i)-\sum_{S:X_S\ne\varnothing}(\#S-1)V(X_S).
\end{equation}
Indeed at almost every output in the union, the distinct supports
of the contributing translates intersect pairwise. Their union has
cardinality at most one plus the sum of their cardinalities minus
one per support, as seen by appending the supports one by one.
Integrate this inequality.

Within the star at $i$ each support of size at least two gives a
\emph{spoke}. We call the vertex of $\D_d$ with $x_i=1$ the \emph{center} of the star, the numbers
$1-x_i$ the \emph{distances} or \emph{levels} of its points, and the exponential
variable of the coordinate $i$ the \emph{center exponential}. The supports
outside $i$ are disjoint between spokes. We may concentrate the mass
outside $i$ of each spoke on a different single coordinate, keeping
the ambient dimension. This preserves the volume of every subfamily
in the star. For a nonempty list of targets the normalized volume of
their common translate intersection is
\[
 \left(2-\sum_l\max_x x_l\right)_+^d,\qquad u_+=\max(u,0),
\]
by subtracting the respective maxima. Their sum is unchanged by
the concentration, as any spoke with multiple targets already
has just one other coordinate. Use inclusion and exclusion.
The probability $P$ that $i$ occurs is also unchanged. Conditional
on the center exponential being $t$, the hit on a spoke with
smallest distance $a$ has probability
$\exp(-ta/(1-a))$ by multiplying the other exponential tails.
These events are conditionally independent, and a center point
makes $P=1$.

For a spoke with nearest and farthest distances $a\le A$, write
\[
 D=A-a,\qquad R=1-D,\qquad b=1-A.
\]
For a singleton spoke take $a=A$. We will allocate charges to spokes
so that each nonempty star has volume at least $P$ plus its total
charges. For strictness it suffices that some star has a strict
inequality whenever two distinct targets share a coordinate.
A singleton spoke costs $a$, giving $\#S-1$ in total over
$i\in S$ for a support carrying just one point. For a double spoke
the two endpoint charges must sum to at least $2-R^d=V(X_S)$.
Our usual charge at $i$ is
\begin{equation}\label{usual}
 A+a(1-R^{d-1})=a+1-R^d-b(1-R^{d-1}).
\end{equation}
At the other endpoint $a,b$ are exchanged, so the two usual charges
sum to $2-R^d$. In dimension at least four we will occasionally
change the split while preserving this sum. With these charges
\eqref{starsum} proves Theorem~\ref{edge} for finite sets. A pair
with intersecting supports occurs in some nonsingleton star, and
disjoint supports give distinct labels and disjoint translate
interiors. It remains to prove that every star pays these charges and $P$.

\subsection*{One point per spoke}

We record the estimates from the proof of Lemma~\ref{stars}.
For one point per spoke and an optional center point, order all
distances $0\le s_1\le\cdots\le s_n<1$. Put $b_j=1-s_j$ and
$\eta=1$ if $s_1=0$, otherwise $\eta=0$. Then $n\le d+\eta$ and
the volume is at least $S_n$, where
\[
 S_1=1,\qquad S_j=1+(1-b_j^{j-\eta})S_{j-1}.
\]
Indeed adding translates in descending order, point $l$ contributes
the probability that the displacement coordinates on spokes $j>l$
are all below $s_j$. Expose these coordinates in descending order.
By simplex slicing the fractions of remaining mass are independent,
with tails $(1-u)^{d-n+j}$ on $[0,1]$. Actual coordinates are no
larger than these fractions. Lowering exponents to $j-\eta$ and
summing the resulting products gives the recurrence. With
$h=j-1-\eta$ and $b=b_j$, for $j\ge2$,
\begin{equation}\label{gain}
 S_j-S_{j-1}-s_j=b-b^{h+1}S_{j-1}
 \ge b(1-b^h)^{j-1}.
\end{equation}
Use $S_{j-1}\le\sum_{r=0}^{j-2}(1-b^h)^r$.

When $\eta=0$, conditioning on the center exponential and
substituting $t=bu$ bounds the probability increment from the
$j$-th point in ascending order by
\[
 b\int_0^\infty e^{-u}(1-e^{-s_j u})^{j-1}\,du
 = b\prod_{l=1}^{j-1}\frac{l s_j}{1+l s_j}
 < b(1-b^{j-1})^{j-1}.
\]
For the integral use $v=e^{-s_j u}$ and integrate by parts.
The strict comparison uses $(1-s_j)^{j-1}(1+(j-1)s_j)<1$.
For $\eta=1$ every subsequent probability increment vanishes.
Since $S_1$ pays $s_1$ plus the first probability, the star pays
all distances and $P$, strictly for $n\ge2$. In the exceptional
case $n=2,\eta=1$ use the original $2-b_2^d>1+s_2$.

\subsection*{Inserting a farther point}

Suppose a near point is present and we insert $A>a$. In the
new translate use displacement $t$ uniform on the simplex.
The part with $u=t_i<D$ avoids both the near translate and
any vertex translate at $i$, giving fraction $1-R^d$ before
interference from other spokes. A level $c$ on another spoke $k$
can interfere only for $u\ge A-c$ and $t_k\ge c$. Its volume
density in $du$ when usable is $d(1-u-c)_+^{d-1}$. If two levels
are usable the smaller one suffices. Thus there are at most two
intervals per other spoke, each using a fixed level.
If $1-u-c\le B$ at the start of each interval, an interval of
length $l$ costs at most $B^d-(B-l)_+^d$. By concavity in $l$
and total length at most $D$ per spoke, the loss is at most
\begin{equation}\label{loss}
 L_d(B,D)=2(d-1)\left[B^d-(B-D/2)_+^d\right].
\end{equation}
We may always take $B=b$. Call a distance small if below
$\tau$, where $\tau=1/2$ for $d\ge4$ and $\tau=3/5$ for $d=3$.
Call the insertion ordinary if $A\ge\tau$ or every level on
every other spoke is at least $\tau$. Then
$B=\min(b,1-\tau)$ suffices. The ratio $L_d(B,D)/B$ increases
weakly with $B>0$, by integrating $d(B-u)_+^{d-1}/B$ from $0$
to $D/2$.

Appendix~\ref{highstars} completes the estimate of a star for $d\ge4$, and
Appendix~\ref{tetrahedron} for $d=3$. This proves Theorem~\ref{edge} for finite sets.

\section{Proofs of Theorems~\ref{restricted}, \ref{edge} and~\ref{random}}\label{final}

\subsection*{Labels on finite sets}
Section~\ref{edges} proves Theorem~\ref{edge} for finite sets.
Let $X$ be a finite set as in Theorem~\ref{random}. On the projection to each factor
of dimension at least three use Theorem~\ref{edge} for finite sets, and on triangles use
Theorem~\ref{triangle}. Choose the labels independently in the factors and iterate
\eqref{integral}, which for finite sets needs only finitely many points and
measurable label events. This gives $\E N_K(X)\le V_K(X)$. If $X$ contains two
distinct compatible points, take a factor in which they differ last. The argument
after \eqref{integral} gives strictness. Conversely pairwise antipodal
targets have different label tuples almost surely and disjoint translate
interiors. This proves Theorem~\ref{random} for finite sets.

\subsection*{Labels on arbitrary sets}
We now treat arbitrary sets and check measurability.
For each fixed label tuple, in each factor use as variables the
ratios $t_j/t_i$ for $j\ne i$ with $i$ the specified label.
These variables jointly have an absolutely continuous law by
the smooth change of variables on the open simplices. An occurrence
on $X$ requires a witness positive at the specified coordinates,
with these variables at least the corresponding ratios $x_j/x_i$
in every factor. Strict occurrence is an open event, a union of
open orthants. Weak occurrence implies strict occurrence after
any positive common increase of all variables. Thus the difference
lies on the boundary of the strict event. This boundary is null:
on each line parallel to the all-ones vector in the positive
orthant, any boundary point followed by a positive step gives an
interior point, by approximation from the open event. Use
Lebesgue completion.

An increasing sequence of finite sets exhausting a countable
dense subset of $X$ therefore detects the same labels in the
limit almost surely, since strict wins persist. For the volume
we use Lemma~\ref{closure}. The open sum $X+\intr K$
is exhausted by using the dense subset, so both sides converge.
For triangles
one can alternatively apply Theorem~\ref{triangle} to $\overline X$,
as the strict occurrences agree. For the higher-dimensional
restrictions we use only finite subsets, where the support
condition persists.

To retain strictness of the expected bound under passage to
arbitrary sets, take a fixed compatible pair of distinct targets
and a factor on which they differ. In one restricted simplex of
dimension at least three, the support condition allows only
finitely many points with support of size at least three.
On each open edge meeting $X$, take the two extreme points
of the closure of its intersection with $X$, possibly vertices. Keep also all vertex targets, all
larger supports and the chosen pair if present. This finite set
lies in the closure, retains the support condition and detects
all labels of the closure by monotonicity along each edge.
Its expected count is the same as on $X$ and its volume is at most
$V_K(X)$. This proves strictness for the one-factor assertion.
For triangle projections use the compact assertion just noted.

For a product with more than one assigned factor, take the
differing factor last as $B$. Use finite approximations containing
the chosen pair. On the open intersection of the two $A$-translates
of that pair, where $A$ is the product of the other factors, the nonnegative slice differences
$V_B(R_u)-\E N_B(R_u)$ for the approximations converge to a
strictly positive value. Indeed the limiting slice family is the
union of the increasing finite slice families, still containing
the pair of projections. Both quantities converge there by the
single-factor argument. Fatou's lemma in the slice estimate
therefore gives strictness for the product.
Finally pairwise antipodal sets are finite by Section~\ref{labels}, so they are covered by
the finite case. This proves Theorems~\ref{edge} and~\ref{random}.

\subsection*{The number of lights}
\begin{proof}[Proof of Theorem~\ref{restricted}]
First let $X$ be finite. In each factor $\D_d$ to which a condition applies, the finite
projection $S$ has a random assignment of labels in $\supp x$ to the points $x\in S$
such that for every fixed $Z\subseteq S$ the expected number of labels on $Z$ is at
most $V_{\D_d}(Z)$, strictly if $Z$ contains two distinct compatible points.
For condition \ref{condtriangle} this is Theorem~\ref{triangle}, and for \ref{condedge}
it is Theorem~\ref{edge}. For \ref{condmerge} it is Lemma~\ref{mergedlabels}. For
\ref{condcycle} use the assignment of Lemmas~\ref{exact} and~\ref{cycle}, for which
the expected number is $M(Z)$, and Theorem~\ref{maxima}. For \ref{conddegree} use
Lemma~\ref{degree}. All points with a given label $i$ are served by the light $v_i$.

Designate the exceptional factor, or any one if none is exceptional,
and use there Theorem~\ref{main} for one simplex, proved in Section~\ref{onesimplex}.
Adjoin the other factors one at a time
by \eqref{fiber} and \eqref{integral}. The assignments remain valid
on each subset of the original projections. If a compatible
pair differs in any factor other than the designated
one, take that factor last for strictness. If the pair differs
only in the designated factor, at every adjoining step both
points have the same new component. They belong together to at
least one projected label class. Strictness on that class propagates
by the second inequality of \eqref{fiber} and then \eqref{integral},
starting from Section~\ref{onesimplex}. Pairwise antipodality gives equality
by Section~\ref{labels}.

For arbitrary $X$ keep a finite subset with one point for each
tuple of supports that occurs in $X$, retaining in addition any chosen
distinct compatible pair. The tuple determines which lights serve a point, so the
minimum is unchanged. The conditions pass to subsets of the projections. For
\ref{condmerge} keep the original blocks: positivity at the representative still characterizes
positivity on its block, and the restriction on distinct merged
points passes to subsets, so Lemma~\ref{mergedlabels} applies with these blocks. Volume is monotone, and pairwise antipodal sets are
finite. This proves the result.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix
\section{Stars in dimension at least four}\label{highstars}

We continue the proof in Section~\ref{edges} for $d\ge4$, with the notation used there.
For ordinary insertions \eqref{loss} gives
\[
 \frac{L_d(B,D)}B\le
 2(d-1)2^{1-d}(1-R^d)
 <2d\,2^{1-d}(1-R^{d-1})\le1-R^{d-1},
\]
by comparing the geometric sums for $0<R<1$. Thus the gain
strictly pays the increase in \eqref{usual}. With fewer than two
spokes having small points, start with the near points and any
center vertex and use ordinary insertions throughout.

Otherwise, on each spoke having small points keep the largest
small distance $s$. If this keeps a far point $A$ in place of
$a<A$, allocate here the charge $A+L_d(a,D)$. At the opposite
endpoint the far distance $1-a$ exceeds $1/2$. Its insertion
is ordinary, so there we can allocate $b+1-R^d-L_d(a,D)$.
The sum is still $2-R^d$. These changes never conflict since
both distances cannot be small at both ends.

For these extra terms we have, with $C=11/10$,
\begin{equation}\label{smallcost}
 L_d(a,D)\le W_d(A),\qquad
 W_d(s)=\min\{Cs^4,(d-1)s^d/2\}\quad (A<1/2).
\end{equation}
Indeed $L_d(a,D)\le d(d-1)Da^{d-1}$, at most
$(d-1)(1-1/d)^{d-1} A^d\le(d-1)A^d/2$ by maximization and
the binomial theorem. Also the integrand $2d(d-1)(a-u)_+^{d-1}$
in \eqref{loss} decreases with $d\ge4$ for $a\le1/2$.
Writing $v=a/A$, the fourth-dimensional ratio is
\[
 6[v^4-((3v-1)/2)_+^4].
\]
By differentiation its maximum is $2v^3$ at
$v=1/[3-2(2/3)^{1/3}]<81/100$, giving \eqref{smallcost}.

Let $s_1\le\cdots\le s_m$ be the retained small distances,
$m\ge2$, and $a_j\le s_j$ the corresponding near levels.
Let $P_0$ be the center probability on these spokes with the original
near levels and any center vertex. We show that the retained points,
with at most one additional original point, have volume strictly above
\begin{equation}\label{small}
 P_0+\sum_{j=1}^m (s_j+W_d(s_j)).
\end{equation}

\subsection*{Three or more small spokes}

For three such points put $s=s_2$, $t=s_3$.
The volume is at least that in dimension four. Indeed the
reverse insertion formula of Section~\ref{edges} tests at most two displacement
coordinates against fixed thresholds, and appending coordinates
contracts the original ones under the normalized exponential
coupling. In dimension four the volume is
\[
 3-(1-s)^4-2(1-t)^4+(1-s-t)^4.
\]
This exceeds $1+2s+t+C(2s^4+t^4)$. The difference is concave
in $s\in[0,t]$ by two differentiations. At zero the difference
is $1-(1-t)^4-t-Ct^4$, positive by concavity on $[0,1/2]$
and the endpoint values. At $s=t$ it is
$t[1+6t-20t^2+(13-3C)t^3]$, whose bracket is concave and
positive at the endpoints.

For a longer list, each appended point at distance $s\ge2/5$
adds at least $1-(d-1)(1-s)^d$ by the pair overlap formula.
This is at least $1-3(1-s)^4>s+Cs^4$, by monotonicity in $d$
and concavity of the difference in $s$ on $[2/5,1/2]$.
It remains to start with a list of at least four distances all
below $2/5$ if $s_4<2/5$. Apply the recurrence in Section~\ref{edges}
to just this initial list. The surplus through three beyond
$1+s_1+s_2+s_3$ is at least
\[
 b_3(1-b_3^2)^2-s_2^2
 \ge (67/125)s_3^2 >3Cs_3^4
\]
by \eqref{gain} and $s_1\le s_2$. For $4\le j\le d$ with
$s=s_j<2/5$, \eqref{gain} is at least
$(3/5)(8s/5)^{j-1}>(d-1)s^d/2$.
Indeed $8s/5<1$ and $(3/2)(8/5)^{d-1}>(d-1)/2$ starting at
$d=4$ and then by induction. This proves \eqref{small} for $m\ge3$.

\subsection*{Two small spokes}

Write $s=s_1,t=s_2$. The two retained translates give at least
$2-(1-t)^4$. The further amount needed in \eqref{small} is at most
\[
 H(s,t)-(1-P_0),\qquad H=s+t-1+(1-t)^4+C(s^4+t^4).
\]
For $t\le2/5$ we have $H\le H(t,t)<0$ by convexity of the
diagonal and its endpoint values. For $2/5\le t\le1/2$,
$H$ increases in each variable and $H(3/10,1/2)<0$, so take
$s\ge3/10$.

If the vertex occurs, add it. Otherwise if some $s_j-a_j\ge9/100$
add that near point. Its overlap with one retained point is at most
$(91/100)^4$ and with the other at most $(1-s)^4$, using the same
bounds for the vertex. Thus the gain is at least
\[
 1-(91/100)^4-(1-s)^4>H(s,1/2).
\]
The difference is concave and positive at $3/10$ and $1/2$.

In the remaining case conditioning on the center exponential gives
\[
 1-P_0=\frac{a_1a_2(2-a_1-a_2)}{1-a_1a_2}
 \ge\tfrac43(s-9/100)(t-9/100).
\]
The factor multiplying $a_1a_2$ decreases in each argument.
The lower bound exceeds $H(s,t)$. The difference decreases in $s$,
so take $s=t$. The diagonal derivative of $H$ is at least
$2-4(3/5)^3>(8/3)(1/2-9/100)$, and at $t=1/2$ the lower bound
exceeds $H(1/2,1/2)=1/5$. This proves \eqref{small}.

\subsection*{Finishing the star}

Append the near point on each remaining spoke in increasing
distance $h\ge1/2$. There are at most $d$ earlier points,
including the possible extra point. Put $b=1-h$. The gain is at
least $1-db^d\ge h+b/2$. The probability increase, computed on
the original near levels even if their translates were omitted,
vanishes with a vertex. Otherwise the first two small spokes
each have conditional miss probability at most $1-e^{-t}$ at
center exponential $t$. Substituting $t=bu$ bounds the increase by
\[
 b\int_0^\infty e^{-u}(1-e^{-bu})^2\,du
 =\frac{2b^3}{(1+b)(1+2b)}\le b/2.
\]
Now add every uncounted far level at least $1/2$ by ordinary
insertion, using the adjusted charge if the other endpoint
allocated the corresponding changed charge above. Inequality \eqref{small}
already supplies strictness here. If an opposite end uses the
adjusted gain without strictness, the end with two small levels
and the changed charge has supplied strictness. This proves the
required total estimate.

\section{Stars in a tetrahedron}\label{tetrahedron}

We complete the proof in Section~\ref{edges} for $d=3$, with the notation used there.
Here we use \eqref{usual} at both ends. The loss estimate on its
own can leave a small shortfall, which we cover using the volume
from a few points of the star. The cutoff is now $3/5$.

\subsection*{Ordinary insertions}

An ordinary insertion falls short of its required increase by at
most the positive part of
\[
 L_3(B,D)-bD(2-D),\qquad B=\min(b,2/5).
\]
This shortfall is below $1/100$, and is possible only for $B>1/3$
and $D<1/4$. To see this, at $B=1/3$ the ratio $L_3(B,D)/B$ is
$2D-3D^2+3D^3/2$ for $D\le2/3$, and $4/9$ thereafter.
It is at most $D(2-D)$. At $B=2/5$ the difference
$L_3(B,D)-BD(2-D)$ for $D\le4/5$ is
\[
 (4/25)D-(4/5)D^2+D^3/2.
\]
It is negative from $1/4$ through $4/5$ by convexity after division
by $D$, and thereafter the loss is constant and the budget increases.
Below $1/4$ the expression is at most
$(4/25)D-(27/40)D^2<1/100$. The ratio comparison after
\eqref{loss} and $b\ge B$ transfer both bounds.

A shortfall requires three spokes with all near distances below $4/5$.
Indeed a missing other spoke or one with near distance at least $4/5$
reduces the loss to at most $3D(B^2+1/25)$ by the same slice densities.
This is below $(7/4)BD$ on $1/3\le B\le2/5$ by checking endpoints.
The inserted spoke itself has $A<2/3$ if there is a shortfall,
and if $A\ge3/5$ then $a>7/20$.

Suppose fewer than two spokes have small points. Start with
the near levels and any center vertex, then make all insertions
ordinarily. If a shortfall is possible the second smallest of
the three near distances is $x\in[3/5,4/5)$. Without a vertex
the second gain in the recurrence of Section~\ref{edges} beyond $x$ is
$(1-x)x$, while the probability increment is at most
$(1-x)x/(1+x)$. The difference is at least $1/25$ since
$(1-x)x^2/(1+x)\ge (1/5)(3/5)^2/(9/5)$.
With a vertex the corresponding third position gives at least
$(1-x)x^2$ beyond $x$ by \eqref{gain} and the probability is
already one. Both cover the possible total shortfall strictly.
Without any shortfall strictness follows from the starting star
if nonsingleton. A single point followed by an insertion gives
strictness because the actual loss is zero and $bD(2-D)>0$.

\subsection*{Keeping one extra point}

Suppose at least two spokes have small points. On each spoke
retain its largest small distance if available, otherwise its
near distance. Call these three distances $A\le B\le C$, now
using letters for different spokes. With just two spokes,
put $C=1$ by adding a dummy target at the unused coordinate
vertex. Its cost and extra volume are one and it cannot win at
the center. Thus $A,B<3/5$ and $C\le1$.
Let $p$ be the maximum relative drop $(x-a)/x$ from a retained
distance $x$ to its corresponding near level $a$, setting $p=1$
if the center vertex occurs. Write
\[
 \lambda=1-p,\qquad \beta=\min(p,1/2),\qquad
 q=\max(1/10,2\beta(1-\beta)).
\]
Budget $x+qx^2$ for each small retained level $x$.
If $x$ is the far level then the extra cost in \eqref{usual}
is at most $2a(x-a)\le qx^2$. Otherwise $x$ is the near
level. A later ordinary insertion there can incur a shortfall
only for $x>7/20$, when $qx^2>1/100$.
If $C\ge3/5$ budget $C+(1-C)/30$ instead for that spoke.
When a shortfall is possible there $C<2/3$, so the extra again
exceeds $1/100$.

It suffices to pay these budgets plus $P$ strictly with the three
retained points and at most one more. We may then insert all
uncounted far levels of distance at least $3/5$ ordinarily.
Omitted near levels need never be added. The probability $P$
is always computed on the original points.

The retained translates have union ratio
\[
 V_0=3-(1-B)^3-2(1-C)^3+(1-B-C)_+^3
\]
by the intersection formula. Write $F(a,b,c)$ for the probability
that three specified coordinates of a uniform displacement are
below the respective thresholds. Add the vertex if present,
otherwise a near point realizing $p$ if $p>0$. Its gain is at least
\[
 F(pA,B,C).
\]
For a vertex take any spoke as its own. For its own spoke with retained distance $x$ require the
displacement coordinate below $px$, and on the others require
coordinates below the retained distances. This avoids all three
translates. Multiplying the smallest threshold by $p$ gives the
least probability. To check this, slice on the remaining coordinate.
For sides $a\le b$ the rectangle area below coordinate sum $h\ge0$ is
\[
 [h^2-(h-a)_+^2-(h-b)_+^2+(h-a-b)_+^2]/2.
\]
At fixed positive product $ab$ this increases weakly as $a$
increases up to $b$. On $b<h<a+b$ its derivative is
$(b-a)(a+b-h)/a$, and the other ranges are immediate.
Thus $(pA,B)$, whose smaller side is at most $\min(A,pB)$, gives no more area than $(A,pB)$, and likewise
for $C$. For $p=0$ we use no extra point.

For three near levels define the probability of missing the center by
\[
 J(a,b,c)=\int_0^\infty e^{-t}
 (1-e^{-ta/(1-a)})(1-e^{-tb/(1-b)})(1-e^{-tc/(1-c)})\,dt,
\]
with endpoints interpreted by limits. Thus $1-P$ is at least
$J(\lambda A,\lambda B,\lambda C)$, or $J(\lambda A,\lambda B,C)$
if $C\ge3/5$. This holds also with a vertex, when $\lambda=0$.
The function $J$ is increasing and separately concave. Differentiating
in $a$ inside $(0,1)$ and putting $t=(1-a)u$ gives the integral of
$ue^{-u}$ times the other two factors evaluated at $(1-a)u$.
This decreases with $a$. The differentiation is justified locally
by exponential decay. Hence $J/(abc)$ decreases weakly in each
positive argument. Integration gives
\[
 J(x,x,x)=\frac{6x^3}{(1+x)(1+2x)},\qquad
 J(x,x,1)=\frac{2x^2}{1+x}.
\]

\subsection*{Three scalar comparisons}

From $V_0+F(pA,B,C)-1$ plus the stated lower bound for $1-P$,
subtract the budgets. The resulting difference is concave in $A$.
It is also concave in $C$ separately on $[B,3/5]$ and $[3/5,1]$
using the corresponding formulas. Indeed $F$ is separately concave
by the decreasing slice areas, and for $V_0$ use
$6(1-B-C)_+\le12(1-C)$. At $3/5$ the small formula is worse,
using the larger budget and smaller miss. Holding $p$ fixed we
therefore need only $A=0$ or $A=B$, and $C=B,3/5$ or $1$.
These are scalar tests independent of realizability at the endpoints.

For $A=0,C\le3/5$, drop $F,J$ and use $q\le1/2$.
The lower bound is concave in $B$ on $[0,C]$ by
$6(1-B-C)_+\le6(1-B)$. At $B=0$ it is $C(2-7C/2+C^2)$
and at $B=C$ it is at least $C(1+2C-5C^2)$, both positive
for $0<C\le3/5$. For $C=1$ use the first estimate with $B$
in place of $C$. In the original reductions $B>0$.

Now let $A=B=x$, $0<x\le3/5$. If $C=1$ then
$F(px,x,1)\ge3px^2[2-(1+p)x]$ by the two-coordinate formula.
The difference divided by $x$ is at least
\[
 1-3x+x^2+x\left[3p(2-(1+p)x)+
              \frac{2(1-p)^2}{1+\lambda x}-2q\right].
\]
The bracket is at least $13/15$. Replace $x$ by $3/5$ in the
first term and the denominator by $8/5$. For $q=2p(1-p)$ this gives
$5/4-23p/10+69p^2/20$, minimized at $1/3$. For $p\ge1/2$ it gives
$1/4+17p/10-11p^2/20$, and for $q=1/10$ it is at least
$5/4-1/5$ by the same increasing quadratic before subtracting $2q$.
Hence the full bound is at least $1-(32/15)x+x^2>0$.

For $C=x$ or $C=3/5$ we claim
\begin{equation}\label{box}
 F(px,x,C)+J(\lambda x,\lambda x,\lambda C)>5q C x^2.
\end{equation}
Before cutting at coordinate sum one the box contributes $6px^2 C$
in simplex units. At most $[(1+p)x+C-1]_+^3$ is lost by the
corner simplex. Divided by $x^2 C$ this costs at most $(p+1/3)^3$
since $x\le C\le3/5$. The miss term divided by $x^2 C$ is at least
\[
 \frac{6(1-p)^3}{(1+3(1-p)/5)(1+6(1-p)/5)}
 \ge(5/3+3p/2)(1-p)^3.
\]
Use the decreasing ratio for $J$, then the tangent at zero of
the convex reciprocal product including its numerator $6$,
whose value exceeds $5/3$ and slope exceeds $3/2$.
Subtracting $10p(1-p)$ from
$6p-(p+1/3)^3+(5/3+3p/2)(1-p)^3$ gives
\[
 44/27-47p/6+19p^2/2+p^3(11/6-3p/2)>0
\]
by negative discriminant of the quadratic. This proves \eqref{box}
for $q=2p(1-p)$. For $p\ge1/2$ subtract a further $10(p-1/2)^2$.
The remaining quadratic is concave and positive at both endpoints
of $[1/2,1]$. For $q=1/10$ we have $p<1/10$ and even the displayed
polynomial exceeds $1/2$. This proves \eqref{box} throughout.

At $C=x$ the required difference is therefore strictly above
\[
 x^2[3-5x+5qx-3q]=x^2(1-q)(3-5x)\ge0.
\]
At $C=3/5$ it exceeds
\[
 34/125+x-3x^2+x^3+q(x^2-9/25)
 \ge34/125-9/50+x-5x^2/2+x^3>0
\]
by concavity and positivity at the endpoints. This completes
the tetrahedral proof.

\end{document}